\documentclass[11pt,a4paper]{article}

\usepackage[margin=1in]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs}
\usepackage{array}
\usepackage{enumitem}
\usepackage{microtype}
\usepackage{needspace}
\usepackage[hidelinks]{hyperref}
\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}

\theoremstyle{definition}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\F}{\mathbb{F}}
\newcommand{\Z}{\mathbb{Z}}

\newcommand{\R}{\mathbb{R}}

\newcommand{\cF}{\mathcal{F}}
\newcommand{\cJ}{\mathcal{J}}

\newcommand{\cQ}{\mathcal{Q}}
\newcommand{\one}{\mathbf{1}}
\newcommand{\spanop}{\operatorname{span}}

\title{Linear Proof Ceilings for Bounded-Arity and Fixed-Depth Copy-Lemma Relaxations in Secret Sharing}

\author{Qian Peng\thanks{Corresponding author. \href{mailto:qianpeng@student.unimelb.edu.au}{\texttt{qianpeng@student.unimelb.edu.au}}. ORCID \href{https://orcid.org/0009-0009-2486-2485}{0009-0009-2486-2485}.} \and Peiwei Wu\thanks{ORCID \href{https://orcid.org/0009-0008-3096-1669}{0009-0008-3096-1669}.}}
\date{7 December 2026}

\hypersetup{pdfauthor={Qian Peng and Peiwei Wu},pdftitle={Linear Proof Ceilings for Bounded-Arity and Fixed-Depth Copy-Lemma Relaxations in Secret Sharing},pdfkeywords={secret sharing, entropy inequalities, polymatroids, copy lemma, linear rank inequalities},pdflang={en}}
\newcommand{\pubdoi}[1]{\href{https://doi.org/#1}{doi:\,\nolinkurl{#1}}}
\begin{document}

\maketitle

\begin{abstract}
Shannon inequalities can force a share of order $n$ in a perfect secret sharing scheme on $n$ participants. Can a fixed number of applications of the Copy Lemma prove a superlinear lower bound? For every access structure and every depth $k$ we construct one normalized polymatroid on the original variables that extends along any prescribed history of at most $k$ tuple copies. Each conditioning set may contain original variables and any earlier copies. The maximum share at the root is $2^kb_kn$, where $b_0=1$ and $b_k=(5\cdot3^{k-1}+1)/2$ for $k\ge1$. Thus even the intersection of all projected depth-$k$ relaxations has a linear ceiling for fixed $k$. With a common original conditioning set, an $m$-page extension gives the smaller factor $2m-1$, or $m$ when the dealer is outside that set. We also prove an exponential dependence on arity for unconditional linear rank inequalities and construct multilinear schemes over a common field for disjoint V\'amos substitution trees, allowing both port types in the same tree.

\end{abstract}

{\small\noindent\emph{Keywords.} secret sharing, entropy inequalities, polymatroids, copy lemma, linear rank inequalities.\par\noindent\emph{2020 Mathematics Subject Classification.} 94A62, 94A17.\par}

\section{Introduction}

In a perfect secret sharing scheme an authorized set of participants recovers the secret, and the shares of an unauthorized set are independent of it. Let $P$ be the set of $n$ participants, $d$ the dealer, and $\Gamma$ the family of authorized sets. For a secret of positive entropy write $h(X)=H(X)/H(d)$, where $H(X)$ is the joint entropy of the variables indexed by $X$. The two requirements become one equation,
\begin{equation}\label{eq:access}
h(A\cup\{d\})=h(A)+u(A)\qquad(A\subseteq P),
\end{equation}
where $u$ is $0$ on $\Gamma$ and $1$ elsewhere. Write $\sigma(\Gamma)$ for the infimum of the maximum normalized share entropy over perfect schemes for $\Gamma$. Let $\sigma(n)$ be its maximum over access structures on $n$ participants, and define $\Sigma(n)$ analogously for the sum of the share entropies.

Every access structure has a perfect scheme \cite{ISN1987}. Nir's general construction gives an upper bound of $2^{0.494n+o(n)}$ on total share size for a one-bit secret \cite{Nir2026}. For lower bounds, one can minimize share size over polymatroids satisfying \eqref{eq:access} and $h(\{d\})=1$. Csirmaz obtained $\Omega(n/\log n)$ this way and also showed that Shannon inequalities cannot certify more than $n$ for the maximum share \cite{Csirmaz1997}. Williamson obtained matching orders $\Omega(n)$ for the maximum and $\Omega(n^2)$ for the total using Shannon inequalities alone \cite{Williamson2026}. The gap for unrestricted schemes leaves a question about the method itself: which strengthened entropy relaxations can prove more?

One strengthening adds an inequality in a fixed number of grouped variables. Beimel and Orlov treated four- and five-variable inequalities and several other families \cite{BeimelOrlov2011}. Mart\'in, Padr\'o, and Yang gave a polynomial ceiling for any fixed number of groups \cite[Theorem~6.2]{MPY2015}. Williamson subsequently gave a linear ceiling with central-binomial coefficient for arbitrary overlapping groups \cite{Williamson2026b}. We include a different proof, using pairs of participants, because it identifies a further obstruction that depends on the signs of the coefficients in a single inequality.

Another strengthening adjoins a tuple with the same conditional law as an existing tuple and imposes conditional independence from the old variables. A single such step is the Copy Lemma. Book extensions and adhesivity give its polymatroid formulation \cite{Csirmaz2013,BoegeBoltStudeny2024}. Successive copies underlie many non-Shannon inequalities and improved bounds for particular access structures \cite{ZhangYeung1998,DFZ2006,Matus2007,FKMP2020,GurpinarRomashchenko2019}. The size of a conditioning set can grow with $n$, and after the first copy it can contain new variables as well. Our main construction handles these choices: the rank function on the original variables is fixed before the history is chosen, and each history has an extension of that same function.

\subsection{Main results}

\begin{theorem}[Bounded-arity linear ceiling; cf.\ \cite{Williamson2026b}]\label{thm:bounded-arity}
Fix $r \ge 3$ and set $a_r = \binom{r-2}{\lfloor(r-2)/2\rfloor}$. For every $n \ge 1$ and every proper monotone access structure $\Gamma$ on $n$ participants, define on $2^{P \cup \{d\}}$ the function
\begin{equation}\label{eq:hb}
h_b(A) = b\, C_n(|A|), \qquad h_b(A \cup \{d\}) = b\, C_n(|A|) + u(A) \qquad (A \subseteq P),
\end{equation}
where $C_n(t) = nt - \binom{t}{2}$ is the Csirmaz profile and $b = a_r$. Then for every choice of at most $r$ arbitrary (possibly overlapping, empty, or repeated) subsets $G_1, \dots, G_s \subseteq P \cup \{d\}$, there exists a binary linear probability distribution (and a subspace arrangement over every field) whose joint entropies (respectively, joint subspace dimensions) on all unions of $G_1, \dots, G_s$ agree identically with $h_{a_r}$.

Consequently, the linear program imposing \eqref{eq:access}, $h(\{d\}) = 1$, and \emph{all} unconditional information inequalities and \emph{all} linear rank inequalities on at most $r$ grouped variables certifies at most $a_r n$ for $\max_{i \in P} h(\{i\})$ and at most $a_r n^2$ for $\sum_{i \in P} h(\{i\})$ (Williamson \cite{Williamson2026b} obtains the tighter $1 + a_r(n-1)$ by omitting the $b-1$ private loop coordinates per participant). Combined with Williamson's lower bounds \cite{Williamson2026}, the worst-case certifiable bounds for every fixed $r \ge 3$ have exact order $\Theta_r(n)$ and $\Theta_r(n^2)$.
\end{theorem}

For $r = 6, 7, 8, 10$, Theorem~\ref{thm:bounded-arity} yields explicit ceilings $6n, 10n, 20n, 70n$. When one input is reserved solely for the dealer, the sufficient factor drops to $a_{r-1}$, giving $3n, 6n, 10n$ at $r = 6, 7, 8$ (Section~\ref{sec:small-arity}).

Let $c_r$ denote the least $c$ such that for every $n$ and every proper access structure, minimizing the maximum normalized share over the access equations, Shannon inequalities and all unconditional all-field linear rank inequalities on at most $r$ groups gives a value at most $cn$. This rank relaxation bounds multilinear schemes. For unrestricted schemes the corresponding valid rows are information inequalities.

\begin{theorem}[Exponential arity cost for linear rank inequalities]\label{thm:exp-arity}
For every proper monotone access structure $\Gamma$ on a finite participant set $P$, every nonnegative weight vector $c$, and every $L \ge 0$, if every exact multilinear scheme for $\Gamma$ over every finite field satisfies $\sum_{i \in P} c_i h(\{i\}) \ge L h(\{d\})$, then the single unconditional linear rank inequality
\[
\sum_{i \in P} c_i h(\{i\}) \;\ge\; L\bigl(h(\{d\}) - e_\Gamma(h)\bigr),
\qquad
e_\Gamma(h) = \sum_{A \in \min\Gamma} h(d \mid A) + \sum_{F \in \max\bar\Gamma} I_h(d; F),
\]
holds over every field. (This transfer can also be deduced via the partial-to-perfect linear secret sharing reduction of Jafari and Khazaei \cite{JafariKhazaei2023}; our Lemma~\ref{lem:dealer-repair} achieves it directly within the original field and share subspaces.) Combining this transfer with Khazaei's all-field exponential multilinear lower bound \cite{Khazaei2026a} and the $a_r = 2^{O(r)}$ upper bound shows that the universal arity coefficient $c_r$ for all $r$-variable linear rank inequalities satisfies $c_r = 2^{\Theta(r)}$. Moreover, for every $n \ge r-2$ and sufficiently large $r$, there exists an $n$-participant access structure (with all participants essential) for which the specific Csirmaz profile $h_b$ requires $b = 2^{\Omega(r)}$ to satisfy all $r$-group linear rank inequalities.
\end{theorem}

\begin{theorem}[Arbitrary-arity signed-row obstruction]\label{thm:signed-row}
Consider a family, indexed by $J$, of universally valid homogeneous linear information (or linear rank) inequalities $\sum_{E} c_E h(E) \ge 0$ of arbitrary arity, written prior to access-specific substitution. For a row $j$, let $\cF_j$ be the collection of inclusion-maximal members of $\{A \subseteq P : c_{A \cup \{d\}} < 0,\; A \notin \Gamma\}$ (or $\{\varnothing\}$ if empty), and define the pair load
\[
d_j = \max\!\left(1,\, \max_{p \ne q \in P} \bigl|\{F \in \cF_j : p \notin F,\; q \notin F\}\bigr|\right).
\]
For $n=1$ take the inner maximum to be zero. Write $r_j$ for the arity of row $j$, with $a_r=1$ for $r<3$. Put $B=\max(\{1\}\cup\{\min(a_{r_j},d_j):j\in J\})$. Even for infinite $J$ this maximum exists, since every $d_j$ is an integer in $[1,2^n]$. Then $h_B$ is feasible, with maximum share $nB$ and total share $n^2B$. In particular, any proof certifying maximum share $L > n$ must contain a \emph{single} row with $a_{r_j} \ge L/n$ in which some pair of participants is jointly absent from at least $\lceil L/n \rceil$ distinct maximal unauthorized negative-dealer coalitions.
\end{theorem}

We next turn to unbounded-arity Copy-Lemma relaxations. Given a polymatroid $h$ on a finite ground set $V$ and any spine $Z \subseteq V$, an \emph{$m$-page book} over $Z$ is a polymatroid $H$ on the union of $m$ copies $V_1, \dots, V_m$ of $V$ glued along $Z$ such that $H|_{V_i} = h$ for every $i$ and $H(\bigcup_{i=1}^m V_i) = m h(V) - (m-1) h(Z)$ (which implies complete conditional independence of the $m$ pages given $Z$). A \emph{full tuple copy} is the $m = 2$ case; all subtuple copy constraints follow by restriction and the chain rule.

\begin{theorem}[Single-spine $m$-page book and partially adaptive ceilings]\label{thm:single-book}
Let $m \ge 2$ and let $\Gamma$ be any proper access structure on $n$ participants. For $h_b$ defined in \eqref{eq:hb}, an explicit submodular book envelope $H(X) = \min_{Y \supseteq X} g(Y)$ yields an $m$-page polymatroid book over every spine $Z \subseteq P \cup \{d\}$ whenever $b \ge 2m - 1$, and whenever $b \ge m$ if $d \notin Z$. The $2$-out-of-$2m$ access structure shows that neither sufficient threshold can be lowered uniformly for this envelope.

Consequently:
\begin{enumerate}[label=(\roman*),leftmargin=2em]
\item All projections of Shannon constraints after a single unrestricted full-tuple Copy-Lemma extension (over arbitrary spines, with arbitrarily many different single-copy projections combined simultaneously) certify at most $3n$ for the maximum share and $3n^2$ for the total share (improving to $2n$ and $2n^2$ when the dealer is excluded from every spine).
\item Any $k$-step adaptive copy sequence that keeps a fixed original spine $Z$ while allowing step $j$ to condition additionally on arbitrary previously generated auxiliary variables from pages other than its source page certifies at most $(2k+1)n$ for the maximum share and $(2k+1)n^2$ for the total share (improving to $(k+1)n$ and $(k+1)n^2$ when $d \notin Z$).
\end{enumerate}
\end{theorem}

Iterating the superset-minimization formula of Theorem~\ref{thm:single-book} directly across two different spines fails for every positive scale $b > 0$ (Proposition~\ref{prop:min-fails}). The next construction tracks the participant pairs and the dealer copies separately through successive changes of spine.

\begin{theorem}[Uniform linear ceiling for fixed-depth changing-spine Copy-Lemma towers]\label{thm:changing-spines}
Fix $k \ge 0$, set $b_0 = 1$, and for $k \ge 1$ set
\[
b_k = \frac{5 \cdot 3^{k-1} + 1}{2}, \qquad S_k = 2^k b_k n.
\]
For every $n \ge 1$ and every proper access structure $\Gamma$ on $n$ participants, define the root perfect-access polymatroid
\begin{equation}\label{eq:root-tower}
h(A) = S_k |A| - b_k \binom{|A|}{2}, \qquad h(A \cup \{d\}) = h(A) + u(A) \qquad (A \subseteq P).
\end{equation}
This root is common to all histories. For each history of at most $k$ successive full-tuple copies, there exists an extension along that history. At each step the spine may be any subset of the entire current ground set, including original variables, the dealer, and variables introduced by earlier copies. Every intermediate and final rank function is an explicit integer Shannon polymatroid preserving all historical page restrictions and all full and componentwise conditional independence identities.

Consequently, the Shannon LP closure of arbitrarily many projected histories of depth at most $k$ certifies at most $2^k b_k n$ for the maximum share and $2^k b_k n^2$ for the total share. Combined with Williamson's lower bounds \cite{Williamson2026}, the worst-case power of depth-$k$ Copy-Lemma relaxations is precisely $\Theta_k(n)$ and $\Theta_k(n^2)$. In this relaxation, certifying an $\Omega(n\log n)$ maximum-share lower bound requires histories of depth $k\ge\log_6\log n-O(1)$. At depth $k = 2$, the curvature $b_2=8$ is necessary for this rank formula. The resulting $32n$ and $32n^2$ are sufficient ceilings.
\end{theorem}

Disjoint substitutions of V\'amos ports provide a separate test family. Their share size can be controlled by changing the share costs at each internal node according to the sizes of its child subtrees.

\begin{theorem}[Disjoint V\'amos substitution trees]\label{thm:vamos-tree}
Let $\varphi = (1+\sqrt{5})/2$ and $\alpha = \log_\varphi 2 - 1 \approx 0.44042$. Every finite tree of disjoint-leaf substitutions built from the seven-participant V\'amos matroid ports (even arbitrarily unbalanced) on $N$ distinct participants admits perfect secret sharing schemes with information ratio at most $N^\alpha$. The schemes may be chosen multilinear over one finite field common to both port types, even when both occur in the same tree.
\end{theorem}

The projected relaxations in Theorem~\ref{thm:changing-spines} may share the original entropy coordinates. Each history has its own auxiliary variables. Additional constraints identifying auxiliaries in two histories define a different linear program. Section~\ref{sec:vamos} gives an example in which imposing both copy orders on the same auxiliary variables strengthens a bound.

\section{Preliminaries}

Let $P$ be a finite set of $n \ge 1$ participants and $d \notin P$ be the dealer. A \emph{proper monotone access structure} on $P$ is an increasing family $\Gamma \subseteq 2^P$ with $\varnothing \notin \Gamma$ and $P \in \Gamma$. We write $w(A) = \one_{A \in \Gamma}$ and $u(A) = 1 - w(A)$. A set function $h : 2^V \to \R$ is a \emph{Shannon polymatroid} if $h(\varnothing) = 0$, $h(X) \le h(Y)$ for $X \subseteq Y$ (monotonicity), and
\[
\delta h(X, Y) \coloneqq h(X) + h(Y) - h(X \cap Y) - h(X \cup Y) \ge 0 \qquad (X, Y \subseteq V)
\]
(submodularity). We write $h(X \mid Y) = h(X \cup Y) - h(Y)$ and $I_h(X; Y \mid Z) = h(X \cup Z) + h(Y \cup Z) - h(Z) - h(X \cup Y \cup Z)$. We use $I_h(X;Y)=I_h(X;Y\mid\varnothing)$ and omit braces for singleton sets.

An \emph{unconditional information inequality on $r$ variables} is a homogeneous linear inequality $\sum_{J \subseteq [r]} c_J H(X_J) \ge 0$ valid for every tuple of jointly distributed discrete random variables $(X_1, \dots, X_r)$. A \emph{linear rank inequality on $r$ variables} (over all fields, or over a specified field $K$) is a homogeneous linear inequality valid for the dimension function $J \mapsto \dim \sum_{i \in J} U_i$ of every $r$-tuple of finite-dimensional subspaces $(U_1, \dots, U_r)$. In the grouped-variable relaxation \cite{MPY2015}, an $r$-variable inequality may be substituted on any $r$-tuple of subsets $G_1, \dots, G_r \subseteq P \cup \{d\}$ (possibly overlapping, empty, repeated, or containing $d$), where the $i$-th grouped variable represents the joint tuple of variables in $G_i$. Every linear rank inequality valid over $\F_2$ is satisfied by any binary linear distribution (obtained by evaluating linear forms on independent uniform bits); hence any vector $h$ whose restriction to $G_1, \dots, G_r$ is realized by an $\F_2$-subspace arrangement satisfies every unconditional information inequality and every all-field linear rank inequality on those $r$ groups.

The \emph{Csirmaz profile} is $C_n(t) = nt - \binom{t}{2}$ for $0 \le t \le n$. Note that $C_n(0) = 0$, $C_n(1) = n$, $C_n(t+1) - C_n(t) = n - t \ge 1$ for $t < n$, and its second difference is constantly $1$: $C_n(t+1) + C_n(t+1) - C_n(t) - C_n(t+2) = 1$. In the standard pair-coordinate linear representation of $C_n$, one assigns an independent basis vector to each unordered pair $\{i, j\} \subseteq P$ (including loops $\{i,i\}$) and gives participant $i$ the $n$ coordinates incident to $i$; any coalition $A$ of size $s$ then spans exactly $ns - \binom{s}{2} = C_n(s)$ coordinates.

\section{Bounded-arity linear ceilings and signed-row obstructions}\label{sec:bounded-arity}

We want a dealer vector whose membership in a coalition span can be specified on selected coalitions. The following construction puts that vector into the pair-coordinate representation while preserving the participant ranks of every coalition.

\subsection{Marked pair-coordinate realizations}

\begin{lemma}[Single marked block]\label{lem:marked-block}
Let $T \subseteq P$ be nonempty and let $K$ be any field. There exist subspaces $V_i$ ($i \in P$) of a common finite-dimensional $K$-vector space and a nonzero vector $v$ such that for every $A \subseteq P$,
\[
\dim \sum_{i \in A} V_i = C_n(|A|), \qquad v \in \sum_{i \in A} V_i \iff A \cap T \ne \varnothing.
\]
Moreover, if $|T| \ge 2$, the same construction can be carried out using only the off-diagonal pairs $\{i, j\} \subseteq T$ ($i \ne j$), keeping all loop coordinates untouched.
\end{lemma}

\begin{proof}
Keep the ordinary pair-coordinate direct summand on all pairs having at least one endpoint outside $T$ (and, in the off-diagonal variant with $|T| \ge 2$, also on all loop coordinates $\{i,i\}$). Let $E$ be the set of remaining pairs internal to $T$ (all pairs in $T$ in the first version, or all off-diagonal pairs in $T$ when $|T| \ge 2$), and for $i \in T$ let $E_i \subseteq E$ be the star of pairs incident to $i$. Let $\{e_a : a \in E\}$ be the standard basis of $K^E$. For nonempty $B \subseteq E$, set
\[
D(B) = \spanop\{e_a - e_c : a, c \in B\},
\]
which has dimension $|B| - 1$ and lies in the zero-sum hyperplane $\sum_{a \in E} x_a = 0$. Fix a basis vector $v$ with coordinate sum $1$ (e.g., any coordinate vector $e_{a_0}$, or a fresh direction $v$ outside $K^E$). Give each $i \in T$ the internal subspace $Kv + D(E_i)$, and give each $i \notin T$ the zero internal subspace.

Take any $A \subseteq P$ and set $U = A \cap T$. If $U = \varnothing$, the internal span is $0$, so $v$ is absent and the dimension matches the ordinary pair count. If $U \ne \varnothing$, every $E_i$ ($i \in U$) is nonempty (even in the off-diagonal variant since $|T| \ge 2$), and for any distinct $i, j \in U$ the stars $E_i$ and $E_j$ share the edge $\{i,j\} \in E$. Hence any difference $e_a - e_c$ with $a \in E_i$ and $c \in E_j$ splits as $(e_a - e_{\{i,j\}}) + (e_{\{i,j\}} - e_c) \in D(E_i) + D(E_j)$, giving
\[
\sum_{i \in U} D(E_i) = D\!\left(\bigcup_{i \in U} E_i\right).
\]
Since $v \notin D(E)$, the internal span $Kv + D(\bigcup_{i \in U} E_i)$ contains $v$ and has dimension $1 + \bigl(|\bigcup_{i \in U} E_i| - 1\bigr) = |\bigcup_{i \in U} E_i|$, matching the number of ordinary pairs in $E$ incident to $U$. Combining this with the independent external summand gives $\dim \sum_{i \in A} V_i = C_n(|A|)$.
\end{proof}

\begin{remark}[Alternative Vandermonde construction]
Over any field $K$ with $|K| \ge |T|$, Lemma~\ref{lem:marked-block} admits an independent proof using uniform matroids: inside $T$ (with $t = |T|$), assign $t$ independent layers realizing $U_{1,t}, \dots, U_{t,t}$ via Vandermonde columns (or $t-1$ layers $U_{1,t}, \dots, U_{t-1,t}$ in the off-diagonal variant). Any coalition containing $s$ marked participants then has internal rank $\sum_{j=1}^t \min(s, j) = ts - \binom{s}{2}$ (respectively $(t-1)s - \binom{s}{2}$), with the rank-$1$ layer supplying the shared key $v$.
\end{remark}

\begin{lemma}[Pair-allocated multiple marks]\label{lem:pair-packing}
Let $T_1, \dots, T_m \subseteq P$ be a nonempty list of nonempty subsets and let $b \ge 1$ be an integer. Suppose every unordered pair of distinct participants $\{p, q\}$ is contained in at most $b$ of the sets $T_j$, and every singleton $\{p\}$ occurs as an entire set $T_j$ at most $b$ times. Then over every field $K$ there exist subspaces $U_i$ ($i \in P$) and a nonzero dealer vector $v_d$ such that for every $A \subseteq P$,
\[
\dim \sum_{i \in A} U_i = b\, C_n(|A|), \qquad v_d \in \sum_{i \in A} U_i \iff A \cap T_j \ne \varnothing \text{ for all } j \in \{1, \dots, m\}.
\]
\end{lemma}

\begin{proof}
Start with $b$ independent copies of every unordered pair coordinate (including loops). For each $T_j$ of size at least $2$, reserve one copy of each off-diagonal pair $\{p, q\} \subseteq T_j$; by the pair-load hypothesis, different $T_j$ requesting the same pair can be assigned distinct copies. For each singleton $T_j = \{p\}$, reserve one copy of the loop $\{p, p\}$. The reserved coordinate blocks are now pairwise disjoint even when the sets $T_j$ overlap.

Inside each nonsingleton reserved block $j$, apply the off-diagonal construction of Lemma~\ref{lem:marked-block} to obtain a key vector $v_j$ while preserving the exact coordinate count on every coalition. Inside each singleton block $j$, take its reserved loop basis vector as $v_j$. Leave all unreserved coordinates unchanged. Set $v_d = v_1 + \dots + v_m$ in the direct sum of all blocks. Because the blocks are linearly independent, $v_d \in \sum_{i \in A} U_i$ holds if and only if $v_j$ lies in the $j$-th block span of $A$ for every $j$, i.e., if and only if $A \cap T_j \ne \varnothing$ for all $j$. Every coalition's participant span preserves dimension $b\, C_n(|A|)$.
\end{proof}

\begin{lemma}[Interpolating prescribed dealer decisions]\label{lem:interpolate}
Let $\cQ \subseteq 2^P$ be any collection of participant coalitions, and let $F_1, \dots, F_m$ be the distinct inclusion-maximal unauthorized members of $\cQ \cup \{\varnothing\}$. If $b \ge 1$ is at least the maximum number of $F_j$ simultaneously omitting any distinct pair $\{p, q\}$ (in particular, if $b \ge m$), then over every field $K$ there is a subspace arrangement realizing:
\begin{enumerate}[label=(\arabic*),leftmargin=2em]
\item $\dim \sum_{i \in A} U_i = b\, C_n(|A|)$ for every $A \subseteq P$;
\item $\dim(K v_d) = 1$, and $\dim\bigl(K v_d + \sum_{i \in A} U_i\bigr) = b\, C_n(|A|) + u(A)$ for every $A \in \cQ \cup \Gamma$;
\item for every $A \subseteq P$, $v_d \in \sum_{i \in A} U_i$ if and only if $A \not\subseteq F_j$ for all $j = 1, \dots, m$.
\end{enumerate}
\end{lemma}

\begin{proof}
Since $P \in \Gamma$ and $\varnothing \notin \Gamma$, we have $m \ge 1$ and each complement $T_j = P \setminus F_j$ is nonempty. Because the $F_j$ are distinct, any singleton $\{p\}$ occurs at most once among the $T_j$, and a pair $\{p, q\}$ lies in $T_j$ iff $p, q \notin F_j$. Apply Lemma~\ref{lem:pair-packing} to $T_1, \dots, T_m$. A coalition $A$ meets every $T_j$ iff $A \not\subseteq F_j$ for all $j$. Every $A \in \Gamma$ cannot be contained in any unauthorized $F_j$, so $v_d \in \sum_{i \in A} U_i$ (rank increment $0$). Every unauthorized $A \in \cQ$ is contained in some maximal unauthorized $F_j$, so $v_d \notin \sum_{i \in A} U_i$ (rank increment $1$).
\end{proof}

\subsection{Proofs of Theorems~\ref{thm:bounded-arity} and \ref{thm:signed-row}}\label{sec:small-arity}

\begin{proof}[Proof of Theorem~\ref{thm:bounded-arity}]
Pad with empty sets to obtain $r$ groups $G_1, \dots, G_r \subseteq P \cup \{d\}$, and set $B_i = G_i \setminus \{d\}$ and $U_J = \bigcup_{i \in J} B_i$ for $J \subseteq [r]$.

If $U_{[r]} \notin \Gamma$, pick any $p \in P \setminus U_{[r]}$ (which exists since $P \in \Gamma$) and apply Lemma~\ref{lem:pair-packing} to the single mark $T_1 = \{p\}$ with budget $b = a_r \ge 1$. None of the coalitions $U_J$ meets $\{p\}$, so adjoining $v_d$ raises every $U_J$ by $1 = u(U_J)$.

Otherwise, $U_{[r]} \in \Gamma$. Let $\cJ \subseteq 2^{[r]}$ be the collection of inclusion-maximal index sets $J$ such that $U_J \notin \Gamma$. For every $J \in \cJ$ and every $i \in [r] \setminus J$, the set $U_{J \cup \{i\}}$ is authorized while $U_J$ is unauthorized, so $B_i \setminus U_J \ne \varnothing$; choose one representative $x_{J,i} \in B_i \setminus U_J$, and define $T_J = \{x_{J,i} : i \in [r] \setminus J\}$. Then $B_i \cap T_J \ne \varnothing$ if and only if $i \notin J$. Consequently, for every $K \subseteq [r]$, $U_K$ meets every $T_J$ ($J \in \cJ$) if and only if $K \not\subseteq J$ for all $J \in \cJ$, which holds if and only if $U_K \in \Gamma$.

We bound the pair load of $\{T_J : J \in \cJ\}$. For $p \in P$, write $I(p) = \{i \in [r] : p \in B_i\}$. If distinct $p, q$ both lie in $T_J$, they were chosen for different indices outside $J$, so $|I(p) \cup I(q)| \ge 2$ and $J \subseteq [r] \setminus (I(p) \cup I(q))$. Because $\cJ$ is an antichain, the index sets $J \in \cJ$ with $\{p, q\} \subseteq T_J$ form an antichain inside a set of size at most $r - 2$. By Sperner's theorem (LYM inequality), there are at most $a_r = \binom{r-2}{\lfloor(r-2)/2\rfloor}$ such sets $J$. If $T_J = \{p\}$ is a singleton, then $I(p) = [r] \setminus J$, so $J$ is uniquely determined by $p$; hence each singleton occurs at most once.

Applying Lemma~\ref{lem:pair-packing} with $b = a_r$ over any field $K$ yields subspaces $U_i$ and a dealer line $K v_d$. Assign to group $G_i$ the span $\sum_{p \in B_i} U_p$ plus $K v_d$ if $d \in G_i$. Every union of groups has subspace dimension matching $h_{a_r}$. Over $K = \F_2$, evaluating these linear forms on independent uniform bits produces a binary linear distribution whose joint Shannon entropies (in bits) match $h_{a_r}$ on all $2^r$ unions. Since $h_{a_r}$ is independent of the choice of groups, $h_{a_r}$ simultaneously satisfies all unconditional information inequalities and all all-field linear rank inequalities on at most $r$ grouped variables, along with \eqref{eq:access} and $h_{a_r}(\{d\}) = 1$. Evaluating the objectives gives $h_{a_r}(\{i\}) = a_r n$ and $\sum_{i \in P} h_{a_r}(\{i\}) = a_r n^2$.
\end{proof}

\begin{remark}[Dedicated-dealer refinement at small arity]
In the proof of Theorem~\ref{thm:bounded-arity}, one need only index over the $t$ distinct nonempty participant parts $B_i$. If one of the $r$ groups is reserved purely for $\{d\}$, then $t \le r - 1$, reducing the sufficient factor to $a_{r-1}$ (with $a_2 = 1$). At arities $r = 6, 7, 8$, the unrestricted ceilings $6n, 10n, 20n$ thus tighten to $3n, 6n, 10n$ whenever the dealer is supplied as a separate input.
\end{remark}

\begin{proof}[Proof of Theorem~\ref{thm:signed-row}]
Fix a row $\sum_E c_E h(E) \ge 0$ and let $\cF = \cF_j$ be the inclusion-maximal unauthorized coalitions $A$ with $c_{A \cup \{d\}} < 0$ (or $\{\varnothing\}$ if none exist). Apply Lemma~\ref{lem:interpolate} with $\cQ = \cF$ and budget $b \ge d_j$ over $\F_2$ (or any field $K$ for rank inequalities). Let $h^{\mathrm{loc}}$ be the resulting realized rank function. Then:
\begin{itemize}[leftmargin=1.5em]
\item $h^{\mathrm{loc}}(A) = h_b(A)$ for every participant-only set $A \subseteq P$;
\item $h^{\mathrm{loc}}(A \cup \{d\}) = h_b(A \cup \{d\})$ for every authorized $A \in \Gamma$ and for every unauthorized $A$ contained in some $F \in \cF$ (in particular, every negative-coefficient unauthorized dealer term);
\item for every remaining unauthorized $A \notin \Gamma$, $c_{A \cup \{d\}} \ge 0$ and $h^{\mathrm{loc}}(A \cup \{d\}) \le h_b(A \cup \{d\})$ (differing by $0$ or $1$).
\end{itemize}
Therefore $\sum_E c_E h_b(E) \ge \sum_E c_E h^{\mathrm{loc}}(E) \ge 0$. The arity construction also works at any integer budget $b\ge a_{r_j}$: adjoin $b-a_{r_j}$ independent copies of the participant pair coordinates, with zero dealer component in each. This increases the participant contribution to $bC_n(|A|)$ and preserves every decision about the dealer. Thus for each row either construction applies as soon as $b\ge\min(a_{r_j},d_j)$. The budget $B$ in the theorem meets this condition for every $j\in J$. Hence $h_B$ satisfies every row, and its singleton values are $nB$.
\end{proof}

\begin{corollary}[Necessary conditions for superlinear bounds]
Any proof using bounded-arity inequalities that certifies maximum share $L(n) = \Omega(n \log n)$ requires arity $r \ge \log_2 \log n - O(1)$; certifying $L(n) = \Omega(n^{1+\varepsilon})$ requires $r \ge \varepsilon \log_2 n - O(1)$. Regardless of arity, certifying $L(n) = \Omega(n \log n)$ requires a single unconditional row in which some pair of participants is jointly absent from $\Omega(\log n)$ maximal unauthorized negative-dealer coalitions.
\end{corollary}

\begin{remark}[Upper bound on Williamson's original access family]
Williamson's matching-selector access structure \cite{Williamson2026} on $n = 3k$ participants (partitioned into $X, Y, H$ of size $k$ each, where a coalition qualifies if for some $s$ it contains $h_s$ and at least one endpoint of each pair $(X_{i+s},Y_i)$, indices taken modulo $k$) admits an explicit perfect linear scheme with maximum share $k = n/3$: sample independent uniform field elements $R_{s,i}$, give $R_{s,i}$ to $Y_i$ and $X_{i+s}$, and give $S - \sum_{i=1}^k R_{s,i}$ to $h_s$. Every unauthorized coalition misses at least one pad in every present helper's row, giving a bijection between secret fibers. Thus strengthening non-Shannon inequalities on Williamson's unchanged family can never yield $\omega(n)$; any superlinear lower bound requires a new family of access structures.
\end{remark}

\section{Exponential arity cost for linear rank inequalities}\label{sec:exp-arity}

A natural question is whether the exponential coefficient $a_r = \binom{r-2}{\lfloor(r-2)/2\rfloor} = \Theta(2^r / \sqrt{r})$ in Theorem~\ref{thm:bounded-arity} can be improved to $\mathrm{poly}(r)$. We prove that for linear rank inequalities, exponential growth $c_r = 2^{\Theta(r)}$ is unavoidable, even when $n$ is arbitrarily larger than $r$ on the Csirmaz profile.

\begin{lemma}[Dealer-subspace repair]\label{lem:dealer-repair}
Let $\Gamma$ be a proper access structure on $P$, let $c_i \ge 0$ ($i \in P$) and $L \ge 0$, and suppose every exact perfect multilinear scheme for $\Gamma$ over every finite field satisfies $\sum_{i \in P} c_i h(\{i\}) \ge L h(\{d\})$. Then for every subspace arrangement $(D, \{U_i\}_{i \in P})$ over \emph{every} field $K$, with $W_d=D$, $W_i=U_i$, and joint rank function $h(X)=\dim\sum_{x\in X} W_x$,
\begin{equation}\label{eq:repair}
\sum_{i \in P} c_i h(\{i\}) \;\ge\; L\bigl(h(\{d\}) - e_\Gamma(h)\bigr),
\qquad
e_\Gamma(h) = \sum_{A \in \min\Gamma} h(d \mid A) + \sum_{F \in \max\bar\Gamma} I_h(d; F).
\end{equation}
\end{lemma}

\begin{proof}
First assume $K$ is a finite field. Start with $T_0 = D$ and intersect successively with $U_A = \sum_{i \in A} U_i$ for each minimal authorized set $A \in \min\Gamma$. Each intersection reduces dimension by at most $\dim D - \dim(D \cap U_A) = h(d \mid A)$. Let $T$ be the resulting subspace of $D$; then $T \subseteq U_A$ for all $A \in \Gamma$. Next, iterate over each maximal unauthorized set $F \in \max\bar\Gamma$, replacing the current subspace $T$ by a direct complement in $T$ of $T \cap U_F$. Each step drops dimension by at most $\dim(D \cap U_F) = I_h(d; F)$ while preserving all prior inclusions and trivial intersections. The final subspace $D' \subseteq D$ satisfies
\[
\dim D' \ge \dim D - e_\Gamma(h), \qquad D' \subseteq U_A \;\; (\forall A \in \Gamma), \qquad D' \cap U_F = \{0\} \;\; (\forall F \notin \Gamma).
\]
If $D' = \{0\}$, the right-hand side of \eqref{eq:repair} is nonpositive and \eqref{eq:repair} holds trivially. If $D' \ne \{0\}$, sampling a uniformly random linear functional on the ambient finite vector space defines an exact perfect multilinear scheme for $\Gamma$ over $K$ with secret space $D'$ and share spaces $U_i$, so $\sum_i c_i \dim U_i \ge L \dim D' \ge L(\dim D - e_\Gamma(h))$.

For an arbitrary field $K$, represent the finite subspace arrangement by a basis matrix $M$, adjoin the entries of $M$ and the inverse of the product of all its nonzero minors to the prime ring ($\Z$ or $\F_p$), and quotient by a maximal ideal. By the finite-type ring form of Zariski's lemma, the residue field is finite and every minor preserves zero/nonzero status, leaving the entire rank function unchanged \cite{MPY2015}. Hence \eqref{eq:repair} holds over every field.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:exp-arity}]
Khazaei \cite[Theorem~4.7]{Khazaei2026a} constructs an explicit family of $m$-participant access structures $\Gamma_m$ such that every perfect multilinear scheme over every finite field satisfies $\sum_{i=1}^m h(\{i\}) \ge 2^{\alpha m} h(\{d\})$ for a fixed constant $\alpha > 0$ and all sufficiently large $m$. Applying Lemma~\ref{lem:dealer-repair} with $c_i = 1$ and $L = \lfloor 2^{\alpha m} \rfloor$ yields a single $(m+1)$-variable unconditional linear rank inequality. On any normalized perfect-access point, $e_{\Gamma_m}(h) = 0$, so every feasible point of the all-linear-rank relaxation on $r = m + 1$ variables satisfies $\max_i h(\{i\}) \ge L/m = 2^{\Omega(r)} \cdot m$. Thus any universal ceiling $c_r n$ valid for all $n$ and all $r$-group linear rank inequalities must satisfy $c_r \ge L/m^2 = 2^{\Omega(r)}$, matching $a_r = 2^{O(r)}$ from Theorem~\ref{thm:bounded-arity}.

For the assertion with $n\ge r-2$, put $m=r-2$. The construction giving the multilinear lower bound allows dummy participants \cite[Theorems~4.4, 4.6 and 4.7]{Khazaei2026a}. Remove all the dummies from $\Gamma_m$ to obtain its essential core $\Gamma_0$ on $M_0$, with $m_0=|M_0|\le m$. A scheme on the core extends to the original structure by giving every removed participant a constant share. Hence the same total-share lower bound $L=\lfloor2^{\alpha m}\rfloor$ holds on the core. In particular $m_0\ge1$.

Take $n-m_0$ new participants $Z$ and authorize $A\cup B$, for $A\subseteq M_0$ and $B\subseteq Z$, precisely when $A\in\Gamma_0$ and $B=Z$. A pivotal coalition for an old participant remains pivotal after adjoining $Z$. Each new participant is pivotal for the coalition containing everyone else. Thus all $n$ participants are essential. For $0\le s\le m_0$ we have
\begin{equation}\label{eq:cond-csirmaz}
C_n(|Z|+s)-C_n(|Z|)=(n-|Z|)s-\binom{s}{2}=C_{m_0}(s).
\end{equation}
Conditioning on the single group $Z$ therefore gives the scale-$b$ profile for $\Gamma_0$, with dealer rank one and all access equations exact. Conditioning the repair inequality for the core gives a valid unconditional inequality on at most $m_0+2\le r$ groups: in a subspace arrangement this is the quotient by $\sum_{z\in Z}U_z$. On the conditioned profile the inequality requires $b m_0^2\ge L$. Since $m_0\le r-2$, this forces $b=2^{\Omega(r)}$ for every $n\ge r-2$.

\end{proof}

\begin{remark}[Pure information inequalities remain open]
The lower bound of Theorem~\ref{thm:exp-arity} relies on a multilinear lower bound and hence applies to linear rank inequalities. For pure information inequalities alone, even though the $s$-out-of-$r$ threshold structure ($s = \lfloor(r-2)/2\rfloor + 1$) saturates the pair-mark count $a_r$ in Theorem~\ref{thm:bounded-arity} at $r = 6, 7, 8$, its scale-$1$ Csirmaz profile $h_1$ is globally entropic (realized over any finite field $\F_q$ with $q \ge r + 1$ by uniform-matroid layers $U_{1,r}, \dots, U_{r,r}$ with the dealer in layer $s$). Determining whether pure information inequalities allow a $\mathrm{poly}(r)$ universal coefficient remains open.
\end{remark}

\section{Single-spine polymatroid books and sharp one-copy ceilings}\label{sec:single-book}

We now pass from bounded arity to unbounded-arity Copy-Lemma relaxations, starting with an $m$-page book over a single arbitrary spine $Z \subseteq P \cup \{d\}$.

\begin{proof}[Proof of Theorem~\ref{thm:single-book}]
Let $F = Z \cap P$ be the participant part of the spine. The $m$-page book ground set $V_m$ consists of $m$ copies of $P \cup \{d\}$ glued along $Z$. For any subset $X \subseteq V_m$, let $Z_X = X \cap F$, and for each page $i \in [m]$ let $A_i \subseteq P$ denote the projection of $X$ onto page $i$'s participants (so $Z_X \subseteq A_i$). Set $w_i = w(A_i)$, $w_0 = w(Z_X)$, $M = \max_{1 \le i \le m} w_i$, and define the quadratic base
\[
B(X) = b\!\left(\sum_{i=1}^m C_n(|A_i|) - (m-1) C_n(|Z_X|)\right).
\]
Define the raw function $g : 2^{V_m} \to \R$ in two cases:
\begin{itemize}[leftmargin=1.5em]
\item If $d \notin Z$ (private dealers $d_1, \dots, d_m$), set
\[
g(X) = B(X) + \sum_{i : d_i \in X} (1 - w_i), \qquad b \ge m.
\]
\item If $d \in Z$ (shared dealer $d$), set
\[
g(X) = B(X) - \sum_{i=1}^m w_i + (m-1) w_0 + \begin{cases} 1 & \text{if } d \in X, \\ M & \text{if } d \notin X, \end{cases} \qquad b \ge 2m - 1.
\]
\end{itemize}
Finally define $H(X) = \min_{Y \supseteq X} g(Y)$. Monotonicity of $H$ is immediate from the definition, and if $g$ is submodular then $H$ is submodular: for minimizers $U \supseteq X$ and $V \supseteq Y$, $H(X) + H(Y) = g(U) + g(V) \ge g(U \cap V) + g(U \cup V) \ge H(X \cap Y) + H(X \cup Y)$.

\emph{Submodularity of $g$.} It suffices to check elemental defects $\Delta(X; p, q) = g(Xp) + g(Xq) - g(X) - g(Xpq) \ge 0$ for distinct $p, q \notin X$.
\begin{itemize}[leftmargin=1.5em]
\item \emph{Two participants sharing a page (including spine participants).} Since $C_n$ has constant second difference $1$, the defect of $B$ equals $b$ (for two spine participants, $b(m - (m-1)) = b$; for a spine and private participant or two same-page private participants, $b \cdot 1 = b$). Each monotone $0/1$ function has elemental defect in $[-1, 1]$. For private dealers, at most $m$ terms $-w_i$ contribute, so the correction defect is at least $-m \ge -b$. For a shared dealer with $d \in X$, the sum of absolute coefficients on $w_i$ and $w_0$ is $2m - 1$, giving defect at least $-(2m-1) \ge -b$. For a shared dealer with $d \notin X$, since $w_0 = 1$ forces $w_i = M = 1$, the correction $-\sum_i w_i + (m-1)w_0 + M$ always lies in $[-(m-1), 0]$, so its defect is at least $-2(m-1) > -(2m-1) \ge -b$.
\item \emph{Two private participants on distinct pages $j \ne k$.} The defects of $B$, each $w_i$, and $w_0$ are all $0$. The only cross-page term is $M = \max_i w_i$ (when $d \in Z$ and $d \notin X$), whose defect is nonnegative because an OR across disjoint pages satisfies $M(Xpq) = 1 \implies M(Xp) = 1 \text{ or } M(Xq) = 1$.
\item \emph{Pairs involving a dealer.} For a private dealer $d_i$, the marginal $g(X d_i) - g(X) = 1 - w_i$ is decreasing in $X$, and two private dealers have mixed defect $0$. For the shared dealer $d$, the marginal $g(X d) - g(X) = 1 - M$ is decreasing in $X$.
\end{itemize}
Thus $g$ is submodular, and hence $H$ is a normalized monotone submodular function ($g(\varnothing) = 0$ and $g(Y) \ge 0$ for all $Y$ as shown next).

\emph{Page restrictions and conditional independence.} Fix a page $j \in [m]$ and $X \subseteq V_j$. For $Y = X$, $g(X) = h_b(X)$ directly from the formulas. Now take any $Y \supseteq X$. In the private-dealer case, $g(Y) = h_b(Y_j) + \sum_{i \ne j}(h_b(Y_i) - h_b(Y \cap Z)) \ge h_b(Y_j) \ge h_b(X)$ by monotonicity of $h_b$ (which holds since $b(n - t) \ge b \ge 1$ absorbs any drop $-1$ in $u$). The same decomposition holds in the shared-dealer case whenever $d \in Y$ (noting $h_b(Y_j) \ge h_b(X)$ even when $d \notin X$ since $1 - w \ge 0$). Finally, when $d \in Z$ and $d \notin Y$ (hence $d \notin X$), if $w_0 = 1$ then the correction vanishes and $g(Y) = B(Y) \ge b C_n(|A_j|) \ge h_b(X)$. If $w_0 = 0$, the loss from $B(Y)$ is $\sum_i w_i - M \le \sum_{i \ne j} w_i$. Each $i \ne j$ with $w_i = 1$ must have $A_i \supsetneq Z_Y$, contributing $b(C_n(|A_i|) - C_n(|Z_Y|)) \ge b \ge 1 = w_i$ to $B(Y) - b C_n(|A_j|)$. Hence $g(Y) \ge b C_n(|A_j|) \ge h_b(X)$. Therefore $H(X) = h_b(X)$ for every $X \subseteq V_j$, including the empty set and the spine. At the full book $V_m$, no proper superset exists, so $H(V_m) = g(V_m) = m h_b(V) - (m-1) h_b(Z)$, establishing complete conditional independence of the $m$ pages over $Z$.

\emph{Sharpness for this construction.} On $n = 2m$ participants with the $2$-out-of-$n$ threshold access structure, take the spine to consist exactly of two distinct participants $p,q$ (and also $d$ in the shared-dealer case), and let $X$ consist of one private participant $r \notin \{p,q\}$ on every page together with all dealer occurrences. The values of $B$ on $X, Xp, Xq, Xpq$ are $bmn$, $b((m+1)n-m)$, $b((m+1)n-m)$, $b((m+2)n-2m-1)$, with corrections $1, 1-m, 1-m, 0$ (shared dealer) or $m, 0, 0, 0$ (private dealers). To see that the envelope retains all four values, fix a choice of the two spine participants. Adding private participants one at a time costs at least $b$ in the base and can lower the correction by at most one, since every dealer is already present. For $b\ge1$ the minimum at that fixed spine is attained using just the copies of $r$. Among these four possibilities, adding the first spine participant increases the raw value by $b(n-m)-m=m(b-1)\ge0$. Adding the second increases it by $b(n-m-1)$ in the private case and by $b(n-m-1)+m-1$ in the shared case. Thus these are minima over all supersets. Their defects are $b-m$ and $b-(2m-1)$, respectively, proving sharpness of the two thresholds.

\emph{Proof of (i) and (ii).} For (i), set $m = 2$, yielding $b = 3$ (or $b = 2$ when $d \notin Z$). Since every single-copy relaxation over any spine $Z$ projects back onto the \emph{same} original vector $h_3$, arbitrarily many single-copy inequalities across different spines hold simultaneously at $h_3$. For (ii), take the $(k+1)$-page book witness with $m = k + 1$ ($b = 2k+1$ or $k+1$). Because $g$ and $H$ are completely symmetric under permutations of the $k+1$ pages, the transposition exchanging source page $s$ with the fresh page $j+1$ fixes every variable in $Z$ and every auxiliary variable on all other pages, guaranteeing all marginal equalities even for subtuples omitting part of $Z$. Writing $N$ for the fresh private page and $O$ for all earlier private variables, complete independence gives $I_H(N; O \mid Z) = 0$; by the chain rule and submodularity, $I_H(N; O \setminus W \mid Z \cup W) = 0$ for every $W \subseteq O$, confirming every adaptive step's conditional independence in the single $(k+1)$-page witness.
\end{proof}

\begin{proposition}[Failure of direct iterated superset minimization]\label{prop:min-fails}
On $n = 3$ participants $\{a, b, c\}$ with the $1$-out-of-$3$ access structure, take first spine $\{a\}$ (giving private copies $b', c'$) and second spine $\{b, c, b', c'\}$ (neither containing $d$). Directly iterating the raw book sum and superset minimization of Theorem~\ref{thm:single-book} yields an elemental submodularity defect of $-b_0 < 0$ for \emph{every} positive scale $b_0 > 0$. Removing the inner minimization fails as well: the full second book receives rank $8 b_0$, strictly below the first page's required rank $9 b_0$.
\end{proposition}

\begin{proof}
Because neither spine contains a dealer, adding dealers never lowers participant-only minima. Dividing by $b_0$ and writing $c_s = C_3(s) = (0, 3, 5, 6)_s$, let $t, u \in \{0,1,2\}$ count the present private participants on the two first-stage pages. With $a$ present, the first-stage rank is $D(t,u) = c_{1+t} + c_{1+u} - 3$; without $a$, it is $E(t,u) = \min(c_t + c_u, D(t,u))$. When both copies $a, a^*$ are present, the second-stage raw rank is $2D(t,u) - E(t,u)$, whose values at $(t,u) = (1,1), (2,1), (1,2), (2,2)$ are $8, 8, 8, 9$. These already increase under inclusion, hence survive the second minimization; at $X = \{a, a^*, c, c'\}$ and increments $b, b'$, the defect is $8 + 8 - 8 - 9 = -1$, i.e., $-b_0$ before scaling. Without the inner minimization, the second spine $\{b, c, b', c'\}$ has raw rank $10 b_0$ while each first-stage full page has rank $9 b_0$, giving full second-book rank $2(9b_0) - 10b_0 = 8b_0 < 9b_0$.
\end{proof}

\section{Uniform linear ceilings for arbitrary changing-spine copy towers}\label{sec:changing-spines}

In Proposition~\ref{prop:min-fails}, the first minimization changes the rank on the next spine. Subtracting that rank during the second gluing then gives a negative defect. We keep the quadratic contribution as an edge count, so its inclusion--exclusion identity survives gluing exactly. The remaining terms record which copies of the dealer have already been determined by a spine.

\subsection{Construction and proof of Theorem~\ref{thm:changing-spines}}

Fix depth $k \ge 0$, curvature $b = b_k$ (with $b_0 = 1$ and $b_k = (5\cdot 3^{k-1} + 1)/2$ for $k \ge 1$), and modular slope $S = S_k = 2^k b_k n$. We maintain inductively after $j \le k$ doublings a ground set $V_j$ equipped with:
\begin{enumerate}[label=(\arabic*),leftmargin=2em]
\item $2^j$ injective embedded copies of the original ground $P \cup \{d\}$, called \emph{leaves}, where each physical label in $V_j$ is either a participant occurrence (set $P_j$, with $|P_j| \le 2^j n$) or a dealer occurrence;
\item the simple undirected graph $G_j$ on $P_j$ placing an edge between two distinct participant occurrences whenever they lie on a common leaf (counting each edge once regardless of how many leaves contain both endpoints);
\item a signed function $F_j : 2^{V_j} \to \Z$ expressed as an integer combination of monotone Boolean leaf predicates;
\item a partition of the $2^j$ leaves into at most $2^j$ \emph{secret classes} $c$, where the class flag $q_c(X) \in \{0, 1\}$ equals $1$ iff some leaf in class $c$ either has its dealer occurrence in $X$ or has an authorized participant subset in $X$.
\end{enumerate}
For $X\subseteq V_j$, let $e_j(X)$ count the edges of $G_j$ with both endpoints in $X$. Put $B_j(X)=S|X\cap P_j|-b\,e_j(X)$ and $K_j(X)=\sum_c q_c(X)$. The rank function at level $j$ is
\begin{equation}\label{eq:Hj}
H_j(X)=B_j(X)+F_j(X)+K_j(X).
\end{equation}

\textbf{Base case ($j = 0$).} There is one leaf $P \cup \{d\}$, one class $c_0$, $G_0 = K_n$ on $P$, and $F_0(X) = -w(X \cap P)$. Then $e_0(X) = \binom{|X \cap P|}{2}$, $K_0(X) = 1$ iff $d \in X$ or $w(X \cap P) = 1$, and $F_0(X) + K_0(X)$ equals $0$ when $d \notin X$ and $1 - w(X \cap P) = u(X \cap P)$ when $d \in X$. Hence $H_0$ agrees identically with \eqref{eq:root-tower}.

\textbf{Recursive doubling step ($j \to j+1$).} Given any new spine $Z \subseteq V_j$, form $V_{j+1}$ by gluing two copies of $V_j$ along $Z$. For $X \subseteq V_{j+1}$, let $L, R \subseteq V_j$ be the projections of $X$ onto the left and right pages, and $T = L \cap Z = R \cap Z$.
\begin{itemize}[leftmargin=1.5em]
\item \emph{Graph update:} Lift $G_j$ to both pages and take the union $G_{j+1}$. A participant occurrence or an edge of $G_j$ appears in both page images iff all its endpoints lie in $Z$. Finite inclusion--exclusion therefore yields the exact identity
\begin{equation}\label{eq:B-add}
B_{j+1}(X) = B_j(L) + B_j(R) - B_j(T).
\end{equation}
\item \emph{Signed-term update:} Define
\begin{equation}\label{eq:F-add}
F_{j+1}(X) = F_j(L) + F_j(R) - F_j(T).
\end{equation}
Each term in $F_{j+1}$ remains a signed monotone Boolean function depending only on participant coordinates of a single leaf (intersecting with $Z$ merely masks coordinates on that leaf).
\item \emph{Secret-class merge rule:} For each old class $c$ with $q_c(Z) = 1$ (an \emph{active} class, whose secret is either physically on the spine or already reconstructible from the spine), merge its left and right leaf images into a single new class, whose flag is $q_c(L) \lor q_c(R)$. For each remaining old class $c$ with $q_c(Z) = 0$ (a \emph{dormant} class), keep its left and right images as two separate classes with flags $q_c(L)$ and $q_c(R)$.
\end{itemize}

\begin{lemma}[Defect accounting and sharp recurrence]\label{lem:tower-defect}
For $X, Y \subseteq V_j$, let $\nu_j(X, Y)$ be the number of secret classes $c$ at stage $j$ with $q_c(X) = q_c(Y) = 0$. Then:
\begin{enumerate}[label=(\roman*),leftmargin=2em]
\item $\delta K_j(X, Y) \ge -\nu_j(X, Y)$, and at every doubling $\nu_{j+1}(X, Y) \le \nu_j(L_X, L_Y) + \nu_j(R_X, R_Y)$.
\item At $j = 0$, $\delta F_0(X,Y) \ge -1 + \nu_0(X,Y)$, $\delta F_0(X,Y) \le 1$, and $|F_0(X) - F_0(Y)| \le 1$.
\item At $j = 1$, $\delta F_1(X,Y) \ge -3 + \nu_1(X,Y)$, $\delta F_1(X,Y) \le 2$, and $|F_1(X) - F_1(Y)| \le 2$.
\item For all $j \ge 1$, with $b_1 = 3$ and $b_{j+1} = 3b_j - 1$ (closed form $b_j = (5 \cdot 3^{j-1} + 1)/2$),
\begin{equation}\label{eq:F-ind}
-b_j + \nu_j(X, Y) \le \delta F_j(X, Y) \le b_j - 1, \qquad |F_j(X) - F_j(Y)| \le b_j - 1.
\end{equation}
\end{enumerate}
\end{lemma}

\begin{proof}
(i) For any single monotone $0/1$ flag $q_c$, if $q_c(X) = 1$ or $q_c(Y) = 1$ then $q_c(X) + q_c(Y) \ge 1 + q_c(X \cap Y) \ge q_c(X \cup Y) + q_c(X \cap Y)$, so $\delta q_c(X, Y) \ge 0$; otherwise $q_c(X) = q_c(Y) = 0$ and $\delta q_c(X, Y) = -q_c(X \cup Y) \ge -1$. Summing over all classes yields $\delta K_j \ge -\nu_j$. Under doubling, a dormant class splits into two classes (absent on $X, Y$ precisely when absent on $L_X, L_Y$ or $R_X, R_Y$), while a merged class has flag $q_c(L) \lor q_c(R)$, so it is absent from both $X$ and $Y$ only when $q_c$ is absent on both $L_X, L_Y$ \emph{and} both $R_X, R_Y$. Counting gives $\nu_{j+1}(X,Y) \le \nu_j(L_X, L_Y) + \nu_j(R_X, R_Y)$.

(ii) Since $F_0 = -w$, $|\delta F_0| \le 1$ and $|F_0(X) - F_0(Y)| \le 1$. If $\nu_0(X, Y) = 1$, then $q_{c_0}(X) = q_{c_0}(Y) = 0$, hence $w(X \cap P) = w(Y \cap P) = 0$, so $\delta(-w)(X,Y) = w((X \cup Y) \cap P) \ge 0 = -1 + \nu_0$.

(iii) By \eqref{eq:F-add}, pullbacks preserve unions and intersections, so $\delta F_1 = \delta F_0(L_X, L_Y) + \delta F_0(R_X, R_Y) - \delta F_0(T_X, T_Y)$. Adding two copies of the lower bound in~(ii) and subtracting $\delta F_0(T_X, T_Y) \le 1$ yields
\[
\delta F_1 \ge -3 + \nu_0(L_X, L_Y) + \nu_0(R_X, R_Y) \ge -3 + \nu_1(X, Y).
\]
For the upper bound, write $F_1 = -w_L - w_R + w_T$. If $w_T(X) = w_T(Y) = 0$, then $\delta w_T(X, Y) = -w_T(X \cup Y) \le 0$ while $\delta(-w_L), \delta(-w_R) \le 1$, giving $\delta F_1 \le 2$. If $w_T(X) = 1$ (or symmetrically $w_T(Y) = 1$), then $T \subseteq L, R$ forces $w_L(X) = w_R(X) = 1$, whence $\delta w_L(X, Y) \ge 0$ and $\delta w_R(X, Y) \ge 0$, so $\delta F_1 \le \delta w_T(X, Y) \le 1 \le 2$. Finally, $0 \le w_T \le w_L, w_R \le 1$ gives $-2 \le F_1 \le 0$, so $|F_1(X) - F_1(Y)| \le 2$.

(iv) The base case $j = 1$ is (iii). Assuming \eqref{eq:F-ind} at stage $j$, we compute at stage $j+1$:
\begin{align*}
\delta F_{j+1} &= \delta F_j(L_X, L_Y) + \delta F_j(R_X, R_Y) - \delta F_j(T_X, T_Y) \\
&\ge (-b_j + \nu_j(L_X, L_Y)) + (-b_j + \nu_j(R_X, R_Y)) - (b_j - 1) \\
&\ge -(3b_j - 1) + \nu_{j+1}, \\
\delta F_{j+1} &\le (b_j - 1) + (b_j - 1) - (-b_j) = 3b_j - 2 = b_{j+1} - 1, \\
|F_{j+1}(X) - F_{j+1}(Y)| &\le |F_j(L_X) - F_j(L_Y)| + |F_j(R_X) - F_j(R_Y)| + |F_j(T_X) - F_j(T_Y)| \\
&\le 3(b_j - 1) \le 3b_j - 2 = b_{j+1} - 1.
\end{align*}
Solving $b_1 = 3$, $b_{j+1} = 3b_j - 1$ gives $2 b_j = 5 \cdot 3^{j-1} + 1$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:changing-spines}]
We verify all four polymatroid and copy properties at every stage $j \le k$.

\emph{1. Submodularity.} Call a pair $(X, Y)$ in $V_j$ \emph{compatible} if no edge of $G_j$ inside $X \cup Y$ crosses between $X \setminus Y$ and $Y \setminus X$. On a compatible pair, the participant projections of $X$ and $Y$ on every single leaf are nested (one contains the other), because every leaf induces a clique in $G_j$. Hence every leaf-supported signed term in $F_j$ has zero defect, giving $\delta F_j(X, Y) = 0$. Moreover, for each class $c$, $q_c(X \cup Y) = q_c(X) \lor q_c(Y)$ (a dealer lies in $X$ or $Y$, and any winning leaf has all its observed participants in whichever side contains the larger leaf projection), while $q_c(X \cap Y) \le q_c(X) \land q_c(Y)$; thus $\delta K_j(X, Y) \ge 0$, and $\delta B_j(X, Y) = 0$, so $\delta H_j(X, Y) \ge 0$.

If $(X, Y)$ is \emph{not} compatible, there is at least one crossing edge in $G_j$ between $X \setminus Y$ and $Y \setminus X$. Direct edge counting gives $\delta B_j(X, Y) = b \cdot |\{\text{crossing edges}\}| \ge b \ge b_j$. By Lemma~\ref{lem:tower-defect}(i), using~(ii) at $j=0$ and~(iv) at $j\ge1$, $\delta(F_j + K_j)(X, Y) \ge (-b_j + \nu_j) - \nu_j = -b_j$, so $\delta H_j(X, Y) \ge b - b_j \ge 0$.

\emph{2. Monotonicity and normalization.} Clearly $H_j(\varnothing) = 0$. Adding a dealer occurrence changes only the monotone flags in $K_j$. Adding a participant occurrence $p \notin X$ increases $B_j$ by at least $S - b(|P_j| - 1) \ge S - b(2^k n - 1) = b \ge b_j$, while $K_j$ is monotone. At $j=0$, adding $p$ can lower $F_0=-w$ by at most one, which is covered by $b\ge1$. At $j\ge1$ the oscillation bound $|F_j(Xp)-F_j(X)|\le b_j-1$ applies. Thus $H_j$ is a Shannon polymatroid.

\emph{3. All page restrictions.} Let $X \subseteq V_{j+1}$ lie entirely inside the left page. Then $R = T \subseteq L$. By \eqref{eq:B-add} and \eqref{eq:F-add}, $B_{j+1}(X) = B_j(L)$ and $F_{j+1}(X) = F_j(L)$. For every active class ($q_c(Z) = 1$), $q_c(L) \lor q_c(T) = q_c(L)$ since $T \subseteq L$; for every dormant class ($q_c(Z) = 0$), $q_c(T) \le q_c(Z) = 0$, so its right copy contributes $0$. Hence $H_{j+1}(X) = H_j(L)$. By symmetry, the right page restricts identically to $H_j$. Inductively, every historical page and copy identity is preserved.

\emph{4. Full and componentwise conditional independence.} At the full ground set $V_{j+1}$, we have $L = R = V_j$ and $T = Z$. Thus $B_{j+1}(V_{j+1}) = 2 B_j(V_j) - B_j(Z)$ and $F_{j+1}(V_{j+1}) = 2 F_j(V_j) - F_j(Z)$. For each old class $c$, $q_c(V_j) = 1$; if $c$ is active ($q_c(Z) = 1$), it contributes $1 = 2 \cdot 1 - 1$ to $K_{j+1}(V_{j+1})$; if $c$ is dormant ($q_c(Z) = 0$), its two split copies contribute $2 = 2 \cdot 1 - 0$. Therefore
\[
H_{j+1}(V_{j+1}) = 2 H_j(V_j) - H_j(Z).
\]
Consequently $I_{H_{j+1}}(V_{j+1}^{\mathrm{left}} \setminus Z;\, V_{j+1}^{\mathrm{right}} \setminus Z \mid Z) = 0$. By submodularity and the chain rule, every pair of subtuples of the two private parts is conditionally independent given $Z$. Any partial or grouped copy is realized by maintaining the full tower in the background and exposing the requested subtuples. Because the root vector \eqref{eq:root-tower} is independent of the sequence of spines, arbitrarily many projected depth-$k$ histories can be combined in one LP, certifying at most $S_k = 2^k b_k n$ for the maximum share and $n S_k = 2^k b_k n^2$ for the total share. Finally, $2^k b_k = 2^{k-1}(5 \cdot 3^{k-1} + 1) \le 6^k$ for $k \ge 1$, so certifying $L(n) = \Omega(n \log n)$ requires $k \ge \log_6 \log n - O(1)$.
\end{proof}

\subsection{The depth-two curvature threshold \texorpdfstring{$b_2=8$}{b2 = 8}}

\begin{proposition}[Sharpness at depth two]\label{prop:sharp-8}
Take $n = 4$ participants $\{0, 1, 2, 3\}$ with the $3$-out-of-$4$ threshold access structure (dealer labelled $4$). Choose first spine $\{0, 1, 2\}$ (mask $7$, copying $3 \mapsto 5$ and $4 \mapsto 6$) and second spine $\{0, 1, 3, 5\}$ (mask $43$, copying $2 \mapsto 7$, $4 \mapsto 8$, $6 \mapsto 9$). For every modular slope $S$, the elemental submodularity defect of $H_2$ at $X = \{2, 3, 4, 5, 7\}$ and increments $0, 1$ equals \emph{exactly} $b - 8$.
\end{proposition}

\begin{proof}
The four embedded leaves (participant quartet; dealer) are $(0,1,2,3;4)$, $(0,1,2,5;6)$, $(0,1,7,3;8)$, and $(0,1,7,5;9)$. Both spines contain at least three participants of every active leaf and hence reconstruct all secrets, leaving a single merged secret class whose flag equals $1$ on all four sets $X, X0, X1, X01$ (since $4 \in X$). Counting participants, internal edges of $G_2$, and signed leaf evaluations $F_2$:

\begin{center}
\begin{tabular}{@{}lrrrr@{}}
\toprule
Set & $|P_2 \cap \cdot|$ & $e_2(\cdot)$ & $F_2(\cdot)$ & $K_2(\cdot)$ \\
\midrule
$X$    & $4$ & $4$  & $0$  & $1$ \\
$X0$   & $5$ & $8$  & $-4$ & $1$ \\
$X1$   & $5$ & $8$  & $-4$ & $1$ \\
$X01$  & $6$ & $13$ & $0$  & $1$ \\
\bottomrule
\end{tabular}
\end{center}

Indeed, on $X0$ (or $X1$), every one of the four leaves has three observed participants (winning), while every first-step seam restriction has two observed participants (losing) and the second-spine intersection has two observed participants on each first-stage page (losing), giving $F_2(X0) = F_2(X1) = -4$. On $X01$, all four leaves win ($-4$), both first-step seams win ($+2$), both second-spine pages win ($+2$), and their common intersection $\{0, 1\}$ loses ($0$), giving $F_2(X01) = 0$. The linear terms $S|\cdot|$ and $K_2$ cancel in the elemental square, leaving
\[
H_2(X0) + H_2(X1) - H_2(X) - H_2(X01) = -b(8 + 8 - 4 - 13) + (-4 - 4 - 0 - 0) = b - 8.
\]
With $S = 16b$ and $b = 7$, the four ranks are $501, 501, 421, 582$, violating submodularity by $501 + 501 < 421 + 582$.
\end{proof}

\section{V\'amos substitution trees and copy bounds}\label{sec:vamos}

To test whether recursive substitution of non-representable matroid ports can produce $\omega(n)$ share complexity, we analyze arbitrarily unbalanced disjoint-leaf substitution trees of the two seven-participant ports of the eight-element V\'amos matroid $V_8$.

\begin{proof}[Proof of Theorem~\ref{thm:vamos-tree}]
We first prove a general tree-composition bound. Suppose a collection of gates admits perfect schemes with normalized share-cost vector at most $(4/3, \dots, 4/3)$ and, for every distinguished child coordinate, at most $1$ at that child and $2$ at every other child. Set $\varphi = (1+\sqrt{5})/2$ and $\alpha = \log_\varphi 2 - 1 \approx 0.44042$ (note $\alpha < 1/2$ since $\varphi^3 = 2\varphi + 1 > 4$). We show by induction on the tree height that any disjoint-leaf tree on $N$ leaves has information ratio at most $N^\alpha$.

For a nontrivial split let $N_i$ be the number of leaves below child $i$, put $x_i=N_i/N$, and let $x=\max_i x_i$. If each local cost $w_i$ is strictly below $x_i^{-\alpha}$, products along root-to-leaf paths are strictly below $N^\alpha$. A one-leaf tree has ratio one. To choose the local costs, note that
\[
2x^{-\alpha}+(1-x)^{-\alpha}\ge4,\qquad 0<x<1 .
\]
The left side is strictly convex. Its unique minimizer has $x/(1-x)=2^{1/(1+\alpha)}=\varphi$ and the minimum is $(1+\varphi)^{1+\alpha}=4$. The minimizing $x$ is irrational, whereas $N_i/N$ is rational. Thus the inequality is strict at every split of a finite tree.

If $x^{-\alpha}>4/3$, the uniform scheme fits all children strictly. Otherwise take a rational $h$ with $1<h<x^{-\alpha}\le4/3$ sufficiently close to $x^{-\alpha}$ that $4-2h<(1-x)^{-\alpha}$. A rational mixture of the uniform scheme and the scheme distinguished at a largest child has heavy cost at most $h$ and other costs at most $4-2h$. Every other $x_i$ is at most $1-x$, as required. Mixtures over a common field are realized by parallel blocks after clearing denominators.

It remains to obtain the two local schemes over one field. Mart\'i-Farr\'e and Padr\'o construct a multilinear scheme of maximum cost $4/3$ for one port using four representations over a common sufficiently large finite field \cite[Lemma~5.2 and Theorem~5.4]{MartiFarrePadro2010}. The other port is isomorphic to its dual, and dualizing the linear scheme preserves the field and the share bounds. See also \cite{BeiLiv2008,FKMP2020} for bounds on these ports.

For a distinguished participant $p$, the two induced access structures on the remaining participants are the ports of $V_8\setminus p$ and $V_8/p$. Both minors are representable over a sufficiently large finite extension of the field just chosen. Let $o$ be the mate of $p$. Call a pair $D$ prescribed if $\{p,o\}\cup D$ is a circuit-hyperplane of $V_8$. The dependent triples of $V_8/p$ are exactly the sets $\{o\}\cup D$ for these pairs. Put $o=(0,0,1)$. Partition the other six elements into the prescribed pairs and one singleton for each remaining element. Assign a distinct projective direction in the first two coordinates to each block and use its direction for every element in it. Choose the third coordinates generically. Every unintended collinearity forbids a proper linear condition: for three points other than $o$ at least two distinct directions occur, so some coefficient in their determinant is nonzero. For a triple containing $o$, the determinant vanishes exactly for a coincident direction. Distinct heights in paired directions also keep the points distinct. Only finitely many conditions are excluded. Deletion follows by dualizing the same contraction argument for $V_8^*$, whose circuit-hyperplanes are complements of the five original pair unions. A common finite extension works for the finitely many choices of port and $p$.

Share independent uniform field elements $S$ and $Y$ using the ideal deletion and contraction schemes, respectively. Give $S-Y$ to $p$ and the two corresponding minor shares to everyone else. A coalition avoiding $p$ reconstructs $S$ exactly when it wins in the deletion. A coalition using $p$ can recover $S$ when its remaining members win in the contraction. If it loses even with $p$, both minor share tuples are independent of their respective secrets, and $S-Y$ masks $S$. This is the unit-share construction of Khazaei \cite[Lemma~2.1]{Khazaei2026b}; its costs are at most $(1,2,\ldots,2)$ and all maps are linear over the chosen field.

Use these schemes and the rational mixtures above at the vertices. Take sufficiently many root-secret symbols that each share passed to a child fills an integer number of the child's secret blocks. For example, a multiple of the product of the local secret dimensions suffices: moving down one level divides out at most the parent's local secret dimension and multiplies by an integer share dimension. Use independent randomness at distinct vertices. A losing child coalition has identical share law for every child secret. Its observations therefore reveal nothing beyond the messages to winning children, which form a losing coalition at their parent. Induction gives perfect privacy, and decoding up the tree gives correctness. The resulting maps are linear on the common field and each leaf cost is bounded by the product along its path.
\end{proof}

For the finite benchmarks label the four pairs of the V\'amos matroid $01,23,45,67$. The circuit-hyperplanes are the unions of any two pairs except $45\cup67$. A port authorizes a set when it spans the dealer. Dealer $0$ has three minimal authorized triples (port $V_3$), and dealer $4$ has two (port $V_2$). The twelve one-step tests choose the union of two pairs as the spine and copy one of the other two pairs as a single grouped variable. In the designated two-step test, copy $45$ over $0123$, then copy $67$ over $0123$ and the first copy. The last row imposes both orders on the same two auxiliaries. For entropic data this is valid: given the original spine, sample the two copied tuples independently from their respective conditional laws, independently of the original variables. This one coupling gives the copy identities in both orders. The LP imposes these identities on a Shannon polymatroid. Table~\ref{tab:vamos-lp} gives the optimal value of each designated relaxation, with rational feasible points and matching dual bounds in the source archive.

\begin{table}[ht]
\centering\small
\caption{Exact rational primal-dual optima (largest share entropy / secret entropy) for designated Copy-LP relaxations on the two seven-party V\'amos ports.}
\label{tab:vamos-lp}
\begin{tabular}{@{}lcc@{}}
\toprule
Copy-Lemma LP relaxation & Port $V_3$ (3 min.\ triples) & Port $V_2$ (2 min.\ triples) \\
\midrule
Best single-step test (12 separate LPs) & $9/8$ & $9/8$ \\
All 12 single-step projected tests combined & $9/8$ & $33/29$ \\
Adding designated adaptive two-step copy & $9/8$ & $426/373$ \\
Both copy orders on the same auxiliaries & $9/8$ & $249/218$ \\
\bottomrule
\end{tabular}
\end{table}

Farr\`as, Kaced, Mart\'in, and Padr\'o give the lower bounds $9/8$ and $33/29$ on the ports with three and two minimal triples, respectively \cite[Table~5]{FKMP2020}; see also the earlier port inequalities of Metcalf-Burton \cite{MetcalfBurton2011}. For $V_2$ the optimum $249/218$ with shared auxiliaries is below the lower bound $561/491$ obtained with a different relaxation by G\"urp\i nar and Romashchenko \cite{GurpinarRomashchenko2019}.

For the thirteen-participant example $\Gamma_{13}$ substitute a second copy of $V_2$ at participant $0$ of the first $V_2$, with fresh inner participants. Use heavy cost $6/5$ at the substituted slot and uniform inner cost $4/3$. Both the inner leaf costs and the outer light costs are then at most $8/5$. The archived dual gives $249/218$ as a lower bound for this substitution. Conditioning on an inner losing set that becomes winning upon adding a pivotal participant recovers the outer access structure: that set is unauthorized in the composite, so conditioning preserves dealer entropy and does not increase any conditional share entropy. Thus the published $561/491$ bound on $V_2$ also applies \cite{GurpinarRomashchenko2019,Khazaei2026b}. Together these give the interval $561/491\le\sigma(\Gamma_{13})\le8/5$.

\section{Formal proofs and finite certificates}\label{sec:verification}

The \href{https://github.com/zxcipo753/nonshannon-secret-sharing-ceilings/tree/799732bc733b721bb49e722673ad08b474d462d8}{v1.0.1 archive} contains the Lean sources for the grouped-variable budget, the signed-row construction, the dealer-subspace dimension estimate, and the single-spine and changing-spine polymatroid witnesses. The formal dealer-repair lemma is a subspace statement. The passage to arbitrary fields, the use of Khazaei's lower bound, and the composition of the V\'amos schemes are justified in the text.

Two independent finite enumerations in the archive checked the depth-two construction on the proper access structures with three and four labelled participants. These finite checks include the submodularity obstruction at curvature seven. The numerical values in Table~\ref{tab:vamos-lp} have separate rational primal and dual witnesses. The lifted thirteen-participant certificate is a lower bound.

\section{Further questions}

At fixed arity or copy depth the worst-case certifiable maximum share is of order $n$. The worst-case share size for arbitrary perfect schemes is still open. For linear rank inequalities, $c_r$ grows exponentially; for unconditional information inequalities alone it is open whether a polynomial coefficient suffices.

For varying copy depth the bound is $L(n)\le6^k n$. A certified bound $\Omega(n f(n))$ therefore needs $k\ge\log_6 f(n)-O(1)$. Mere superlinearity forces unbounded depth, while a bound of order $n\log n$ forces depth at least $\log_6\log n-O(1)$. It is open whether a different extension can reduce the exponential dependence on $k$. The pair-load obstruction of Theorem~\ref{thm:signed-row} concerns unconditional inequalities in the original variables, including ones obtained after eliminating auxiliaries. It does not give a separate pair-load condition on each intermediate copy constraint.

\Needspace{7\baselineskip}
\section*{Author contributions and use of AI}

Qian Peng and Peiwei Wu formulated the questions on bounded arity and changing spines, directed the proof strategy, and take responsibility for the paper. Codex and Antigravity contributed to proof exploration, verification scripting, Lean~4 formalization, and drafting the manuscript.


\begin{thebibliography}{99}
\small\setlength{\itemsep}{3pt}\setlength{\parsep}{0pt}\setlength{\parskip}{0pt}

\bibitem{BeimelOrlov2011}
A.~Beimel and I.~Orlov.
Secret sharing and non-Shannon information inequalities.
\emph{IEEE Transactions on Information Theory}, 57(9):5634--5649, 2011. \pubdoi{10.1109/TIT.2011.2162183}.

\bibitem{BeiLiv2008}
A.~Beimel, N.~Livne, and C.~Padr\'o.
Matroids can be far from ideal secret sharing.
In \emph{Theory of Cryptography (TCC 2008)}, LNCS 4948, pp.~194--212, Springer, 2008.
\pubdoi{10.1007/978-3-540-78524-8_12}.

\bibitem{BoegeBoltStudeny2024}
T.~Boege, J.~H.~Bolt, and M.~Studen\'y. Self-adhesivity in lattices of abstract conditional independence models. \emph{Discrete Applied Mathematics}, 361:196--225, 2025. \pubdoi{10.1016/j.dam.2024.10.006}.

\bibitem{Csirmaz1997}
L.~Csirmaz.
The size of a share must be large.
\emph{Journal of Cryptology}, 10(4):223--231, 1997.

\bibitem{Csirmaz2013}
L.~Csirmaz. Book inequalities. \emph{IEEE Transactions on Information Theory}, 60(11):6811--6818, 2014. \pubdoi{10.1109/TIT.2014.2352273}.

\bibitem{DFZ2006}
R.~Dougherty, C.~Freiling, and K.~Zeger.
Six new non-Shannon information inequalities.
In \emph{Proc.\ IEEE ISIT 2006}, pp.~233--236, 2006.

\bibitem{FKMP2020}
O.~Farr\`as, T.~Kaced, S.~Mart\'in, and C.~Padr\'o.
Improving the linear programming technique in the search for lower bounds in secret sharing.
\emph{IEEE Transactions on Information Theory}, 66(11):7088--7100, 2020.

\bibitem{GurpinarRomashchenko2019}
E.~G\"urp\i nar and A.~Romashchenko.
How to use undiscovered information inequalities: Direct applications of the Copy Lemma.
In \emph{Proc.\ IEEE ISIT 2019}, pp.~1377--1381, 2019.
\pubdoi{10.1109/ISIT.2019.8849309}.

\bibitem{ISN1987}
M.~Ito, A.~Saito, and T.~Nishizeki.
Secret sharing scheme realizing general access structure.
In \emph{Proc.\ IEEE GLOBECOM 1987}, pp.~99--102, 1987.

\bibitem{JafariKhazaei2023}
A.~Jafari and S.~Khazaei. Partial secret sharing schemes. \emph{IEEE Transactions on Information Theory}, 69(8):5364--5385, 2023. \pubdoi{10.1109/TIT.2023.3265093}.

\bibitem{Khazaei2026a}
S.~Khazaei.
Rank measures and exponential lower bounds for multilinear secret sharing.
IACR Cryptology ePrint Archive, Report \href{https://eprint.iacr.org/2026/1769}{2026/1769}, 2026.

\bibitem{Khazaei2026b}
S.~Khazaei.
Reverse substitution in secret sharing: The critical one-half threshold and a route to superpolynomial lower bounds.
IACR Cryptology ePrint Archive, Report \href{https://eprint.iacr.org/2026/2652}{2026/2652}, 2026.

\bibitem{MPY2015}
S.~Mart\'in, C.~Padr\'o, and A.~Yang.
Secret sharing, rank inequalities, and information inequalities.
\emph{IEEE Transactions on Information Theory}, 62(1):599--609, 2016. \pubdoi{10.1109/TIT.2015.2500232}.

\bibitem{MartiFarrePadro2010}
J.~Mart\'i-Farr\'e and C.~Padr\'o. On secret sharing schemes, matroids and polymatroids. \emph{Journal of Mathematical Cryptology}, 4(2):95--120, 2010. \pubdoi{10.1515/jmc.2010.004}.

\bibitem{Matus2007}
F.~Mat\'u\v{s}.
Infinitely many information inequalities.
In \emph{Proc.\ IEEE ISIT 2007}, pp.~41--44, 2007.

\bibitem{MetcalfBurton2011}
J.~R.~Metcalf-Burton.
Improved upper bounds for the information rates of the secret sharing schemes induced by the V\'amos matroid.
\emph{Discrete Mathematics}, 311(8--9):651--662, 2011.
\pubdoi{10.1016/j.disc.2011.01.003}.

\bibitem{Nir2026}
O.~Nir. Resolving the worst-case complexity of linear secret sharing. ECCC, TR26-146, revision~1, 18 September 2026. \href{https://eccc.weizmann.ac.il/report/2026/146/}{Report and revisions}.

\bibitem{Williamson2026}
C.~Williamson.
Secret sharing at the Shannon ceiling.
Preprint, 2026. \href{https://arxiv.org/abs/2608.17047}{arXiv:2608.17047}.

\bibitem{Williamson2026b}
C.~Williamson. A linear barrier for bounded-arity information inequalities. Lean~4 repository, 25 November 2026. \href{https://github.com/cw-maths/bounded-arity-secret-sharing/tree/08d2613ba23ab629cb86d31b0152bcab9b1c8eff}{Version of 25 November 2026}.

\bibitem{ZhangYeung1998}
Z.~Zhang and R.~W.~Yeung.
On characterization of entropy function via information inequalities.
\emph{IEEE Transactions on Information Theory}, 44(4):1440--1452, 1998.

\end{thebibliography}
\end{document}